\documentclass[11pt]{article}

\usepackage[a4paper,margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{tikz}
\let\EDMTstandardsection\section
\usepackage{titlesec}
\usepackage{microtype}
\usepackage{tikzpagenodes}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\hypersetup{pdftitle={Euclidean Decomposition of the Multiplication Table},pdfauthor={Fr\'ed\'eric D. W. Heidenthal-K\"onig},pdflang={en}}

\titlespacing*{\section}{0pt}{1.55ex plus .25ex minus .15ex}{0.65ex plus .1ex}
\newcounter{changemark}
\newcommand{\MarginInsertionGlyph}{%
  \begin{tikzpicture}[x=.78ex,y=.78ex,baseline=-.45ex]
    \node[font=\scriptsize\sffamily,inner sep=0pt,outer sep=0pt,text=black!35]
      at (0,1.08) {a};
    \draw[draw=black!35,line width=.52pt,line cap=round,line join=round]
      (-.72,.28)--(0,-.50)--(.72,.28);
  \end{tikzpicture}%
}
\newcommand{\ChangeStart}{%
  \stepcounter{changemark}%
  \tikz[remember picture,overlay]\coordinate (changestart-\arabic{changemark});%
  \begin{tikzpicture}[remember picture,overlay]
    \node[anchor=center,inner sep=0pt,font=\normalsize\ttfamily,text=black!35] at
      ([xshift=12mm]current page.west |- changestart-\arabic{changemark}) {\_};
  \end{tikzpicture}%
}
\newcommand{\ChangeEnd}{%
  \tikz[remember picture,overlay]\coordinate (changeend-\arabic{changemark});%
  \begin{tikzpicture}[remember picture,overlay]
    \node[anchor=center,inner sep=0pt,font=\normalsize\ttfamily,text=black!35] at
      ([xshift=-12mm]current page.east |- changeend-\arabic{changemark}) {\_};
  \end{tikzpicture}%
}

\title{Euclidean Decomposition of the Multiplication Table}
\author{Fr\'ed\'eric D. W. Heidenthal-K\"onig\enspace\enspace\textit{in}\enspace\enspace D\kern0.141em I\kern0.141em A\kern0.141em L\kern0.141em O\kern0.141em G\kern0.141em U\kern0.141em E}
\date{11 March 2026}

\newtheorem{theorem}{Theorem}
\newtheorem{proposition}{Proposition}
\newtheorem{corollary}{Corollary}

\newtheorem{conjecture}{Conjecture}
\theoremstyle{remark}
\newtheorem*{remark}{Remark}

\newcommand{\supp}{D_n^{\mathrm{supp}}}

\newcommand{\ComplementStartMark}{%
  \tikz[remember picture,overlay,baseline]{%
    \coordinate (compstart) at (0,0);%
    \node[anchor=east,inner sep=0pt,text=black,font=\normalsize\bfseries]
      at ([xshift=-4mm]current page text area.west |- compstart) {\_};%
  }%
}
\newcommand{\ComplementEndMark}{%
  \tikz[remember picture,overlay,baseline]{%
    \coordinate (compend) at (0,0);%
    \node[anchor=west,inner sep=0pt,text=black,font=\normalsize\bfseries]
      at ([xshift=4mm]current page text area.east |- compend) {\_};%
  }%
}

\begin{document}
% Microtypography was not enabled in the canonical source.
\microtypesetup{protrusion=false,expansion=false}
% BEGIN HISTORICAL CANON

\maketitle

\begin{tikzpicture}[remember picture,overlay]
\node[
  anchor=north west,
  align=left,
  font=\footnotesize\sffamily,
  text=black!80
] at ([xshift=10mm,yshift=-8mm]current page.north west) {
  \textit{D\'epos\'e le} 11 mars 2026. DOI de version : 10.5281/zenodo.18960359.\\
  \textit{Version canonique :} 13 septembre 2026. DOI de r\'ef\'erence : 10.5281/zenodo.22738109.\\
  30 octobre 2026. \textit{\'Etat : version canonique pr\'ecis\'ee.}
};
\end{tikzpicture}

\begin{tikzpicture}[remember picture,overlay]
  \node[anchor=center,inner sep=0pt] at
    ([xshift=4.5mm,yshift=-19.9mm]current page.north west) {\MarginInsertionGlyph};
\end{tikzpicture}

\begin{abstract}
For an integer \(n\ge1\), consider the products \(ij\) with
\(0\le i,j<n\). Applying Euclidean division by \(n\) to each product,
\[
ij=qn+r,
\qquad
0\le r<n,
\]
yields a pair \((q,r)\) consisting of the quotient and remainder.
We record the joint distribution of these pairs in the \(n\times n\)
multiplication table. Several familiar arithmetic quantities arise naturally as projections of this
array, including quotient and remainder distributions, divisor counts, support,
and the set of distinct products appearing in the multiplication table.
\end{abstract}

\section{Definition}

Let \(n\ge1\). Define
\[
A(n,q,r)
=
\#\{(i,j):0\le i,j<n,\ ij=qn+r\},
\]
for integers \(0\le q,r<n\).
Equivalently,
\[
(q,r)
=
\bigl(\lfloor ij/n\rfloor,\ ij\bmod n\bigr),
\]
so that the identity
\[
qn+r=ij
\]
holds for every pair \((i,j)\).
Since
\[
0\le ij\le(n-1)^2<n^2,
\]
the quotient indeed satisfies \(0\le q<n\).
Thus \(A(n,q,r)\) counts how often the quotient--remainder pair \((q,r)\)
occurs when Euclidean division by \(n\) is applied to the entries of the
\(n\times n\) multiplication table.

\medskip
\noindent
This paper uses the zero-based convention
\[
0\le i,j<n.
\]
In particular, the product \(0\) belongs to the table.

\section{Basic properties}

Each pair \((i,j)\) produces exactly one pair \((q,r)\), hence
\[
\sum_{q=0}^{n-1}\sum_{r=0}^{n-1}A(n,q,r)=n^2.
\]

\noindent
Entries vanish whenever
\[
qn+r>(n-1)^2.
\]

\noindent
Also,
\[
A(n,0,0)=2n-1,
\]
since \(ij=0\) if and only if \(i=0\) or \(j=0\).

\section{Two-dice realization}

Let \(X\) and \(Y\) be independent uniform random variables on
\[
\{0,1,\ldots,n-1\}.
\]
Equivalently, regard \(X\) and \(Y\) as the outcomes of two independent fair
\(n\)-sided dice with these faces. Writing
\[
XY=Qn+R,
\qquad
0\le R<n,
\]
we then have
\[
\Pr(Q=q,R=r)
=
\frac{A(n,q,r)}{n^2}.
\]
The \(n^2\) ordered pairs \((X,Y)\) are equally likely, and
\(A(n,q,r)\) is exactly the number of them whose product has Euclidean
coordinate \((q,r)\).
Thus the normalized master array
\[
\frac{A(n,q,r)}{n^2}
\]
is the joint probability distribution of quotient and remainder obtained by
rolling two fair zero-based \(n\)-sided dice, multiplying their outcomes, and
dividing the product by \(n\).

\section{Two elementary determinant observations}

For \(n\geq 2\), the largest product in the \(n\times n\) multiplication
table is
\[
(n-1)^2=n(n-2)+1.
\]
Therefore
\[
\left\lfloor\frac{ij}{n}\right\rfloor\leq n-2
\qquad
(0\leq i,j<n),
\]
so the quotient \(q=n-1\) does not occur. \ChangeStart
The bound is sharp: for
\(0\leq q\leq n-2\),
\[
(n-1)(q+1)=qn+(n-q-1),
\qquad
1\leq n-q-1<n,
\]
so every quotient \(q=0,1,\ldots,n-2\) occurs. For \(n\geq3\), the last
attained row contains only the maximal product: every other pair has a factor
at most \(n-2\), hence
\[
ij\leq(n-1)(n-2)<n(n-2).
\]
Thus
\[
A(n,n-2,1)=1,
\qquad
A(n,n-2,r)=0\quad(r\neq1).
\]\ChangeEnd
The final quotient row of \(A(n,\cdot,\cdot)\) is identically zero. Hence,
regarded as an \(n\times n\) matrix, \(A(n,\cdot,\cdot)\) is singular.
Its Boolean support matrix
\[
\bigl(\mathbf{1}_{\{A(n,q,r)>0\}}\bigr)_{0\leq q,r<n}
\]
has the same zero row and is therefore likewise singular.

There is also an elementary determinant description of multiplicative
collisions. For any two table positions \((a,b)\) and \((c,d)\), with
\(0\le a,b,c,d<n\),
\[
a\cdot b=c\cdot d
\qquad\Longleftrightarrow\qquad
\det
\begin{pmatrix}
a & c\\
d & b
\end{pmatrix}
=0.
\]
Thus the multiplication table meets singular matrices in two distinct
ways: through the unreachable final quotient row of the master array,
and through pairs of factor witnesses carrying the same product.

\clearpage
\section{Classical projections}

Summing over \(r\) yields the quotient distribution:
\[
\sum_{r=0}^{n-1}A(n,q,r)
=
\#\left\{
(i,j):0\le i,j<n,\
\left\lfloor\frac{ij}{n}\right\rfloor=q
\right\}.
\]

\noindent
Summing over \(q\) yields the remainder distribution:
\[
\sum_{q=0}^{n-1}A(n,q,r)
=
\#\{(i,j):0\le i,j<n,\ ij\equiv r\pmod n\}.
\]

\noindent
Thus the array \(A(n,q,r)\) simultaneously refines both distributions.

\noindent
The slice \(r=0\) counts products equal to multiples of \(n\):
\[
A(n,q,0)
=
\#\{(i,j):0\le i,j<n,\ ij=qn\}.
\]

\noindent
For fixed \(n\), the first row \(q=0\) records products smaller than \(n\):
\[
A(n,0,r)
=
\#\{(i,j):0\le i,j<n,\ ij=r\}.
\]
Hence, for \(0<r<n\),
\[
A(n,0,r)=\tau(r),
\]
since every positive divisor \(d\mid r\) gives exactly one ordered pair
\((d,r/d)\), and both factors lie below \(n\).
Here \(\tau(r)\) denotes the number of positive divisors of \(r\), while
\[
A(n,0,0)=2n-1.
\]

\noindent
The sum of the first column is
\[
\sum_{q=0}^{n-1}A(n,q,0)
=
\#\{(i,j):0\le i,j<n,\ ij\equiv0\pmod n\}.
\]
For fixed \(i\), the number of \(j\bmod n\) satisfying
\[
ij\equiv0\pmod n
\]
is \(\gcd(i,n)\), so
\[
\sum_{q=0}^{n-1}A(n,q,0)
=
\sum_{i=0}^{n-1}\gcd(i,n)
=
\sum_{i=1}^{n}\gcd(i,n).
\]

\noindent
The support projection is given by
\[
S(n,k)
=
\begin{cases}
1,
&
\text{if }
A\!\left(
n,\left\lfloor k/n\right\rfloor,k\bmod n
\right)>0,
\\
0,
&
\text{otherwise},
\end{cases}
\qquad
0\le k<n^2.
\]
Thus
\[
S(n,k)=1
\quad\Longleftrightarrow\quad
k=ij
\text{ for some }0\le i,j<n.
\]

\noindent
The number of distinct products appearing in the \(n\times n\)
multiplication table equals
\[
\#\{(q,r):A(n,q,r)>0\},
\]
since every represented integer has a unique Euclidean coordinate.

\section{Parity and diagonal contributions}

The multiplication table is symmetric under interchange of the indices
\(i\) and \(j\). Hence every off-diagonal pair \((i,j)\) with \(i\ne j\)
contributes together with its transpose \((j,i)\).
Consequently, all off-diagonal contributions to \(A(n,q,r)\) occur in
pairs. The parity of \(A(n,q,r)\) is therefore determined entirely by
diagonal solutions \(i=j\), that is, by squares. Equivalently,
\[
A(n,q,r)
\equiv
\#\{i:0\le i<n,\ i^2=qn+r\}
\pmod2.
\]
Since a fixed cell represents a unique integer, there is at most one such
\(i\). Thus odd entries of the array occur exactly at those cells \((q,r)\)
reached by the square values
\[
0^2,1^2,\dots,(n-1)^2
\]
under the Euclidean decomposition
\[
i^2=qn+r.
\]
\ChangeStart
These \(n\) square values are pairwise distinct and all lie below \(n^2\),
so their Euclidean coordinates are pairwise distinct. Consequently,
exactly \(n\) entries of the array \(A(n,q,r)\) are odd.\ChangeEnd

\section{Example}

For \(n=5\), the array \(A(5,q,r)\), with rows indexed by \(q\) and columns
indexed by \(r\), is
\[
\begin{pmatrix}
9 & 1 & 2 & 2 & 3\\
0 & 2 & 0 & 2 & 1\\
0 & 0 & 2 & 0 & 0\\
0 & 1 & 0 & 0 & 0\\
0 & 0 & 0 & 0 & 0
\end{pmatrix}.
\]

\section{Remark}

Geometrically, the pairs \((i,j)\) are lattice points in the square
\[
0\le i,j<n.
\]
For a fixed quotient \(q\), the condition
\[
\left\lfloor\frac{ij}{n}\right\rfloor=q
\]
is equivalent to
\[
qn\le ij<(q+1)n.
\]
Thus the decomposition \(ij=qn+r\) partitions the square into discrete
bands between successive product-level curves \(ij=qn\). For positive
levels these curves are hyperbolas, while the zero level \(ij=0\)
consists of the coordinate axes. Within each band, \(r\) records the
exact integer product level relative to its lower boundary.
The array \(A(n,q,r)\) therefore records the distribution of lattice points
in these product-level strips together with their remainders modulo \(n\).

This viewpoint is closely related to the hyperbola method of analytic number
theory, where sums over multiplicative structures are analyzed by partitioning
the integer lattice along curves of the form
\[
ij=\text{constant}.
\]

% END HISTORICAL CANON

\clearpage
% The deposited complement has its own page ledger (1--9).
\setcounter{page}{1}
% Restore the article defaults used by the separate complement source.
\let\section\EDMTstandardsection
\normalsize
\microtypesetup{protrusion=true,expansion=true}
% BEGIN HISTORICAL COMPLEMENT

\begin{tikzpicture}[remember picture,overlay]
\node[
  anchor=north west,
  align=left,
  font=\footnotesize\sffamily,
  text=black!80
] at ([xshift=10mm,yshift=-8mm]current page.north west) {
  \textit{Source :} 13 septembre 2026. DOI de r\'ef\'erence : \href{https://doi.org/10.5281/zenodo.22738109}{10.5281/zenodo.22738109}.\\
  30 octobre 2026. \textit{Compl\'ement au canon.}
};
\end{tikzpicture}

\begin{proposition}[One-dimensional multiplicity coordinate]
\ComplementStartMark{}Let \(W_n=\{0,1,\ldots,n-1\}\). For \(0\le k<n^2\), define
\[
M_n(k)=\#\{(i,j)\in W_n^2:ij=k\}.
\]
Then
\[
A(n,q,r)=M_n(qn+r),
\]
and conversely
\[
M_n(k)=A\!\left(n,\left\lfloor\frac{k}{n}\right\rfloor,k\bmod n\right).
\]
Thus, for fixed \(n\), the master array and the complete product-multiplicity
sequence contain the same information in different coordinates.
\end{proposition}

\begin{proof}
The equations \(ij=qn+r\) and \(ij=k\) define the same witness set when
\(k=qn+r\). Conversely, Euclidean division gives the unique coordinate pair of
any \(0\le k<n^2\).
\end{proof}

\begin{corollary}[Positive mass]
For every \(n\ge1\),
\[
\sum_{(q,r)\ne(0,0)}A(n,q,r)=(n-1)^2.
\]
\end{corollary}

\begin{proof}
Since the total mass is \(n^2\) and \(A(n,0,0)=2n-1\), their difference is
\(n^2-(2n-1)=(n-1)^2\).
\end{proof}

\begin{proposition}[Conditioning on a positive product]
Let \(n\ge2\), and let \(X,Y\) be independent and uniform on \(W_n\). Write
\[
XY=Qn+R,
\qquad 0\le R<n.
\]
Then, for \((q,r)\ne(0,0)\),
\[
\Pr(Q=q,R=r\mid XY>0)=\frac{A(n,q,r)}{(n-1)^2}.
\]
Conditioned on \(XY>0\), the variables \(X\) and \(Y\) remain independent and
uniform on \(\{1,\ldots,n-1\}\).
\end{proposition}

\begin{proof}
The event \(XY>0\) is exactly \(\{X>0,Y>0\}\) and has probability
\((n-1)^2/n^2\). All positive ordered pairs had equal original mass \(1/n^2\),
so conditioning makes the \((n-1)^2\) positive ordered pairs equiprobable.
The conditional joint law therefore factors as the product of the two uniform
laws on \(\{1,\ldots,n-1\}\).
\end{proof}

\section*{Remainder arithmetic and the dice law}

\begin{theorem}[Complete remainder law]
Here \(\varphi\) denotes Euler's totient function.
For every \(n\ge1\) and \(0\le r<n\), define
\[
V_n(r)=\sum_{q=0}^{n-1}A(n,q,r).
\]
Then
\[
V_n(r)
=
\sum_{d\mid\gcd(n,r)}d\,\varphi(n/d).
\]
Consequently, if \(X,Y\) are independent and uniform on \(W_n\) and
\(XY=Qn+R\), then
\[
\Pr(R=r)
=
\frac{1}{n^2}
\sum_{d\mid\gcd(n,r)}d\,\varphi(n/d).
\]
In particular, the remainder law depends on \(r\) only through
\(\gcd(n,r)\), with the convention \(\gcd(n,0)=n\).
\end{theorem}

\begin{proof}
Fix \(i\in W_n\) and put \(d=\gcd(i,n)\). The congruence
\[
ij\equiv r\pmod n
\]
has solutions in \(j\) if and only if \(d\mid r\), and then it has exactly
\(d\) solutions modulo \(n\). Indeed, writing \(i=di'\), \(n=dn'\) with
\(\gcd(i',n')=1\), and \(r=dr'\), the congruence reduces to
\[
i'j\equiv r'\pmod{n'},
\]
which has one solution modulo \(n'\), and this lifts to exactly \(d\) residue
classes modulo \(n\).

For each divisor \(d\mid n\), exactly \(\varphi(n/d)\) residues \(i\pmod n\)
satisfy \(\gcd(i,n)=d\); the case \(d=n\) is represented by \(i=0\). Summing
the \(d\) solutions over those \(d\) dividing both \(n\) and \(r\) proves the
formula for \(V_n(r)\). Division by \(n^2\) gives the probability law.
\end{proof}

\begin{corollary}[Zero remainder]
For every \(n\ge1\),
\[
V_n(0)
=
\sum_{i=0}^{n-1}\gcd(i,n)
=
\sum_{d\mid n}d\,\varphi(n/d)
=
n\sum_{d\mid n}\frac{\varphi(d)}{d}.
\]
\end{corollary}

\begin{proof}
The first equality is the remainder-zero projection.
The second is the theorem with \(r=0\). Replacing \(d\) by \(n/d\) gives the
last form.
\end{proof}

\begin{corollary}[Prime characterization by the zero-remainder column]
For \(n\ge2\),
\[
V_n(0)=2n-1
\qquad\Longleftrightarrow\qquad
n\ \text{is prime}.
\]
\end{corollary}

\begin{proof}
If \(n=p\) is prime, every nonzero residue \(i\) satisfies \(\gcd(i,p)=1\),
whereas the term \(i=0\) contributes \(p\). Hence
\[
V_p(0)=p+(p-1)=2p-1.
\]
Conversely, if \(n\) is composite, write \(n=ab\) with
\(1<a,b<n\). The positive witness \((a,b)\) satisfies \(ab\equiv0\pmod n\),
so it contributes beyond the \(2n-1\) zero-product witnesses. Thus
\(V_n(0)>2n-1\).
\end{proof}

\begin{corollary}[Prime-base two-level remainder law]
If \(p\) is prime, then
\[
\Pr(R=0)=\frac{2p-1}{p^2},
\qquad
\Pr(R=r)=\frac{p-1}{p^2}
\quad(1\le r<p).
\]
\end{corollary}

\begin{proof}
For \(r\ne0\), \(\gcd(p,r)=1\), so only \(d=1\) contributes to the complete
remainder law, giving \(\varphi(p)=p-1\). For \(r=0\), the additional divisor
\(d=p\) contributes \(p\varphi(1)=p\).
\end{proof}

\begin{theorem}[Exact Fourier spectrum]
For every integer \(k\) and every \(n\ge1\),
\[
\mathbb E\!\left[e^{2\pi i kR/n}\right]
=
\frac{\gcd(k,n)}{n}.
\]
In particular, every Fourier coefficient is real and nonnegative.
\end{theorem}

\begin{proof}
Since \(R\equiv XY\pmod n\),
\[
\mathbb E\!\left[e^{2\pi i kR/n}\right]
=
\frac1{n^2}
\sum_{x=0}^{n-1}\sum_{y=0}^{n-1}e^{2\pi i kxy/n}.
\]
For fixed \(x\), the inner geometric sum equals \(n\) when \(n\mid kx\) and
\(0\) otherwise. The congruence \(kx\equiv0\pmod n\) has exactly
\(\gcd(k,n)\) solutions modulo \(n\), including the case \(k=0\). Substitution
gives the stated value.
\end{proof}

\begin{theorem}[Quotient--remainder dependence]
Under the two-dice model,
\[
Q\ \text{and}\ R\ \text{are independent}
\qquad\Longleftrightarrow\qquad
n\le2.
\]
\end{theorem}

\begin{proof}
For \(n=1\) and \(n=2\), the quotient is identically zero, hence independent
of \(R\). Let \(n\ge3\). The top attained quotient row \(Q=n-2\) consists only of the maximal product
\((n-1)^2=n(n-2)+1\). Therefore
\[
\Pr(R=1\mid Q=n-2)=1.
\]
But \(\Pr(R=0)>0\), so \(\Pr(R=1)<1\). Hence \(Q\) and \(R\) are not
independent.
\end{proof}

\section*{Further parity structure}

\begin{proposition}[Exact transpose-pair decomposition]
For each cell \((q,r)\), let
\[
D(n,q,r)
=
\mathbf 1_{\{qn+r=i^2\ \text{for some }0\le i<n\}}.
\]
Then there is a nonnegative integer \(B(n,q,r)\) such that
\[
A(n,q,r)=2B(n,q,r)+D(n,q,r),
\]
where \(B(n,q,r)\) counts unordered off-diagonal transpose pairs in the
cell.
\end{proposition}

\begin{proof}
On the witness fibre of a fixed cell, transposition
\((i,j)\mapsto(j,i)\) partitions all off-diagonal witnesses into two-element
orbits. Its fixed points are exactly the diagonal witnesses \((i,i)\), and a
fixed cell contains at most one such witness because it represents one integer.
\end{proof}

\begin{theorem}[Odd cells in a quotient row]
For \(0\le q<n\), put
\[
O_n(q)=\#\{r\in W_n:A(n,q,r)\ \text{is odd}\}.
\]
Then
\[
O_n(q)
=
\left\lceil\sqrt{(q+1)n}\right\rceil
-
\left\lceil\sqrt{qn}\right\rceil.
\]
\end{theorem}

\begin{proof}
By the square-parity theorem, odd cells in row \(q\) correspond
exactly to integers \(i\in W_n\) satisfying
\[
qn\le i^2<(q+1)n.
\]
Since \(i\ge0\), this is equivalent to
\[
\sqrt{qn}\le i<\sqrt{(q+1)n}.
\]
The number of integers in a half-open interval \([a,b)\) is
\(\lceil b\rceil-\lceil a\rceil\). The restriction \(i<n\) is automatic
because \(q<n\).
\end{proof}

\begin{theorem}[Parity of remainder-column totals]
For \(0\le r<n\),
\[
V_n(r)\equiv
\begin{cases}
\mathbf 1_{\{r=0\}}, & n\ \text{odd},\\[0.35em]
0, & 4\mid n,\\[0.35em]
\mathbf 1_{\{r=0\}}+\mathbf 1_{\{r=n/2\}}, & n\equiv2\pmod4,
\end{cases}
\pmod2.
\]
\end{theorem}

\begin{proof}
Summing the square-parity criterion over all quotient rows gives
\[
V_n(r)
\equiv
\#\{i\in W_n:i^2\equiv r\pmod n\}
\pmod2.
\]
On \(W_n\), the involution \(i\mapsto-i\pmod n\) preserves \(i^2\pmod n\),
and all nonfixed pairs cancel modulo two. Its fixed points satisfy
\(2i\equiv0\pmod n\).

If \(n\) is odd, only \(i=0\) is fixed, giving an odd contribution only in
column \(r=0\). If \(n=2m\), the fixed points are \(0\) and \(m\). Their
squares modulo \(2m\) are \(0\) and \(m^2\). If \(m\) is even, then
\(m^2\equiv0\pmod{2m}\), so the two fixed contributions cancel in the zero
column. If \(m\) is odd, then \(m^2\equiv m\pmod{2m}\), leaving odd
contributions in columns \(0\) and \(m=n/2\).
\end{proof}

\begin{corollary}[Odd-prime quadratic-residue pattern]
Let \(p\) be an odd prime. The number of odd cells in remainder column \(r\)
is
\[
\#\{q:A(p,q,r)\ \text{is odd}\}
=
\begin{cases}
1, & r=0,\\
2, & r\ne0\ \text{is a quadratic residue mod }p,\\
0, & r\ \text{is a quadratic nonresidue mod }p.
\end{cases}
\]
\end{corollary}

\begin{proof}
Odd cells in column \(r\) are in bijection with solutions
\(i^2\equiv r\pmod p\). Zero has the unique root zero. Every nonzero quadratic
residue has exactly the two roots \(\pm i\), and a nonresidue has none.
\end{proof}

\section*{Collision geometry and multiplicative energy}

\noindent
Define the ordered collision count
\[
E_n
=
\#\{(a,b,c,d)\in W_n^4:ab=cd\}.
\]

\begin{theorem}[Collision-energy identity]
For every \(n\ge1\),
\[
E_n
=
\sum_{q=0}^{n-1}\sum_{r=0}^{n-1}A(n,q,r)^2.
\]
Equivalently, \(E_n\) is the number of determinant-zero witness matrices
\[
\begin{pmatrix}
 a & c\\
 d & b
\end{pmatrix}
\]
with entries in \(W_n\).
\end{theorem}

\begin{proof}
A cell \((q,r)\) contains \(A(n,q,r)\) ordered factor witnesses to the product
\(qn+r\). Choosing an ordered pair of witnesses in the same cell gives
\(A(n,q,r)^2\) quadruples \((a,b,c,d)\) with \(ab=cd=qn+r\). Different cells
represent different products, so summing over all cells counts every ordered
collision exactly once. The determinant identity gives the equivalent
matrix formulation.
\end{proof}

\begin{theorem}[Primitive parametrization and closed energy formula]
Let \(N=n-1\). Every positive collision
\[
1\le a,b,c,d\le N,
\qquad ab=cd,
\]
has a unique representation
\[
(a,b,c,d)=(gu,vt,gv,ut),
\]
where
\[
g,t,u,v\ge1,
\qquad
\gcd(u,v)=1,
\qquad
g\max(u,v)\le N,
\qquad
t\max(u,v)\le N.
\]
Consequently,
\[
E_n
=
(2n-1)^2+(n-1)^2
+2\sum_{h=2}^{n-1}\varphi(h)
\left\lfloor\frac{n-1}{h}\right\rfloor^2.
\]
\end{theorem}

\begin{proof}
For a positive collision set \(g=\gcd(a,c)\), and write
\(a=gu\), \(c=gv\) with \(\gcd(u,v)=1\). The equation \(ab=cd\) becomes
\(ub=vd\). Euclid's lemma gives \(v\mid b\) and \(u\mid d\), so for a unique
positive integer \(t\),
\[
b=vt,
\qquad
d=ut.
\]
All four parameters are uniquely recovered from the collision, and the window
restrictions are exactly the displayed inequalities.

For a fixed coprime ordered pair \((u,v)\), put \(h=\max(u,v)\). There are
\(\lfloor N/h\rfloor\) choices for each of \(g\) and \(t\), hence
\(\lfloor N/h\rfloor^2\) collisions. For \(h=1\), the only primitive pair is
\((1,1)\), contributing \(N^2\). For every \(h\ge2\), exactly
\(2\varphi(h)\) coprime ordered pairs have maximum \(h\): either \((h,v)\) or
\((u,h)\), with the other coordinate below \(h\) and coprime to it.

Finally, the product zero has exactly \(2n-1\) witnesses, hence contributes
\((2n-1)^2\) ordered pairs of zero-product witnesses. Adding the positive and
zero contributions proves the formula.
\end{proof}

\begin{corollary}[Distinct witness collisions]
The number of ordered pairs of distinct table positions carrying the same
product is
\[
E_n-n^2
=
\sum_{q,r}A(n,q,r)\bigl(A(n,q,r)-1\bigr).
\]
The number of unordered pairs of distinct positions is
\[
\frac{E_n-n^2}{2}
=
(2n-1)(n-1)
+
\sum_{h=2}^{n-1}\varphi(h)
\left\lfloor\frac{n-1}{h}\right\rfloor^2.
\]
\end{corollary}

\begin{proof}
Among the \(E_n\) ordered pairs of equal-product witnesses, exactly \(n^2\)
are identical pairs. Every unordered pair of distinct witnesses has two
orders. Substitution of the closed energy formula gives the final expression.
\end{proof}

\begin{theorem}[Collision Gram matrix]
Index the rows and columns of an \(n^2\times n^2\) matrix \(K_n\) by table
positions \(s=(a,b)\), \(t=(c,d)\in W_n^2\), and put
\[
(K_n)_{s,t}=\mathbf 1_{\{ab=cd\}}.
\]
Then \(K_n\) is positive semidefinite. Its nonzero eigenvalues, with
multiplicity, are exactly the positive values \(A(n,q,r)\). Moreover,
\[
\operatorname{rank}(K_n)=\supp,
\qquad
\operatorname{tr}(K_n^2)=E_n,
\]
where
\[
\supp=\#\{(q,r):A(n,q,r)>0\}.
\]
\end{theorem}

\begin{proof}
Let \(H\) be the \(n^2\times n^2\) indicator matrix whose rows are indexed by
witnesses \(s=(a,b)\in W_n^2\) and whose columns are indexed by cells
\((q,r)\in W_n^2\), with
\[
H_{s,(q,r)}
=
\mathbf 1_{\{ab=qn+r\}}.
\]
Two rows of \(H\) have inner product one exactly when their witnesses have the
same product, so
\[
K_n=HH^{\mathsf T}.
\]
Thus \(K_n\) is positive semidefinite. Distinct columns of \(H\) are
orthogonal, and
\[
H^{\mathsf T}H
=
\operatorname{diag}\bigl(A(n,q,r)\bigr)_{q,r}.
\]
The nonzero eigenvalues of \(HH^{\mathsf T}\) and \(H^{\mathsf T}H\) coincide,
including multiplicity. Hence the nonzero spectrum is precisely the set of
positive multiplicities, and the rank is the number of supported cells.
Finally,
\[
\operatorname{tr}(K_n^2)
=
\sum_{s,t}(K_n)_{s,t}^2
=
E_n.
\]
\end{proof}

\begin{corollary}[Support--energy inequality]
For every \(n\ge1\),
\[
\supp\ge\frac{n^4}{E_n}.
\]
\end{corollary}

\begin{proof}
Apply Cauchy--Schwarz to the \(\supp\) positive entries of the array:
\[
\left(\sum_{q,r}A(n,q,r)\right)^2
\le
\supp\sum_{q,r}A(n,q,r)^2.
\]
The first sum is \(n^2\), and the second is \(E_n\).
\end{proof}

\begin{proposition}[Multiplicity rank and Boolean-support rank need not agree]
Let
\[
A_6=(A(6,q,r))_{0\le q,r<6}
=
\begin{pmatrix}
11&1&2&2&3&2\\
2&0&2&1&2&0\\
2&0&0&2&1&0\\
0&0&2&0&0&0\\
0&1&0&0&0&0\\
0&0&0&0&0&0
\end{pmatrix},
\]
and let \(B_6=\bigl(\mathbf1_{\{A(6,q,r)>0\}}\bigr)\). Then
\[
\operatorname{rank}(A_6)=5,
\qquad
\operatorname{rank}(B_6)=4.
\]
\end{proposition}

\begin{proof}
The final row of \(A_6\) is zero, so \(\operatorname{rank}(A_6)\le5\). The
minor using rows \(0,1,2,3,4\) and columns \(1,2,3,4,5\) has determinant
\[
\det
\begin{pmatrix}
1&2&2&3&2\\
0&2&1&2&0\\
0&0&2&1&0\\
0&2&0&0&0\\
1&0&0&0&0
\end{pmatrix}
=12\ne0,
\]
so \(\operatorname{rank}(A_6)=5\).

In \(B_6\), columns \(0,3,4\) are identical, hence
\(\operatorname{rank}(B_6)\le4\). On rows \(0,1,3,4\) and columns
\(0,1,2,5\), the minor
\[
\det
\begin{pmatrix}
1&1&1&1\\
1&0&1&0\\
0&0&1&0\\
0&1&0&0
\end{pmatrix}
=1\ne0.
\]
Therefore \(\operatorname{rank}(B_6)=4\).
\end{proof}

\begin{conjecture}[Full row rank below the forced zero row]
For every \(n\ge2\),
\[
\operatorname{rank}\bigl(A(n,\cdot,\cdot)\bigr)=n-1.
\]
This statement is not proved here. It was verified by exact finite-field
elimination for every \(2\le n\le80\); the zero final row supplies the matching
upper bound in those individual cases.
\end{conjecture}

\section*{Hyperbola counts and finite-window reconstruction}

\noindent
For an integer \(T\), define
\[
C_n(T)=\#\{(i,j)\in W_n^2:ij\le T\},
\qquad
C_n(-1)=0.
\]

\begin{theorem}[Cumulative reconstruction of the master array]
For every cell \((q,r)\), with \(t=qn+r\),
\[
A(n,q,r)=C_n(t)-C_n(t-1).
\]
For every integer \(T\ge0\),
\[
C_n(T)
=
2n-1
+
\sum_{i=1}^{n-1}
\min\!\left(n-1,\left\lfloor\frac{T}{i}\right\rfloor\right).
\]
\end{theorem}

\begin{proof}
The difference of successive cumulative counts is exactly the number of
witnesses with product equal to \(t\), which is \(A(n,q,r)\). For the second
identity, the \(2n-1\) axis points all have product zero. For fixed
\(1\le i<n\), the positive integers \(j<n\) satisfying \(ij\le T\) are
precisely
\[
1\le j\le
\min\!\left(n-1,\left\lfloor\frac{T}{i}\right\rfloor\right).
\]
Summing over \(i\) gives the formula.
\end{proof}

\noindent
For positive lattice points, put \(N=n-1\) and
\[
H_N(T)=\#\{(i,j):1\le i,j\le N,\ ij\le T\},
\]
with \(H_N(T)=0\) for \(T<1\).

\begin{theorem}[Exact quotient-row hyperbola difference]
For \(0\le q<n\), define
\[
U_n(q)=\sum_{r=0}^{n-1}A(n,q,r).
\]
Then
\[
U_n(q)
=
\mathbf1_{\{q=0\}}(2n-1)
+
H_{n-1}((q+1)n-1)
-
H_{n-1}(qn-1).
\]
Moreover,
\[
H_N(T)
=
\sum_{i=1}^{N}
\min\!\left(N,\left\lfloor\frac{T}{i}\right\rfloor\right)
\qquad(T\ge0).
\]
\end{theorem}

\begin{proof}
For positive products, quotient \(q\) is equivalent to
\[
qn\le ij<(q+1)n,
\]
or, since \(ij\) is integral,
\[
qn\le ij\le(q+1)n-1.
\]
The difference of the two positive-lattice cumulative counts therefore gives
the positive witnesses in row \(q\). When \(q=0\), the row also contains the
\(2n-1\) zero-product witnesses. The formula for \(H_N\) follows by fixing the
first coordinate and counting admissible second coordinates.
\end{proof}

\noindent
Let
\[
D(T)=\sum_{m=1}^{T}\tau(m),
\qquad D(0)=0,
\]
be the ordinary divisor summatory function.

\begin{theorem}[Truncated Dirichlet hyperbola formula]
For every integer \(0\le T<n^2\),
\[
C_n(T)
=
2n-1+D(T)
-2\sum_{k=1}^{\lfloor T/n\rfloor}
\left(\left\lfloor\frac{T}{k}\right\rfloor-n+1\right).
\]
\end{theorem}

\begin{proof}
The quantity \(D(T)\) counts all ordered positive integer pairs \((i,j)\)
with \(ij\le T\). A positive pair lies outside the square
\(1\le i,j<n\) precisely when \(i\ge n\) or \(j\ge n\). Since \(T<n^2\),
these two excluded sets are disjoint.

For the set \(i\ge n\), fix \(j=k\). It is necessary and sufficient that
\(1\le k\le\lfloor T/n\rfloor\), and then
\[
n\le i\le\left\lfloor\frac{T}{k}\right\rfloor,
\]
which gives \(\lfloor T/k\rfloor-n+1\) choices. By symmetry the set
\(j\ge n\) has the same cardinality. Subtracting both excluded sets from
\(D(T)\) and restoring the \(2n-1\) zero-axis witnesses proves the formula.
\end{proof}

\begin{theorem}[First quotient band]
For every \(n\ge1\),
\[
U_n(0)=2n-1+D(n-1).
\]
As \(n\to\infty\),
\[
U_n(0)
=
n\log n+(2\gamma+1)n+O(\sqrt n),
\]
and therefore
\[
\Pr(Q=0)
=
\frac{\log n+2\gamma+1}{n}+O(n^{-3/2}),
\qquad
\Pr(Q=0)\sim\frac{\log n}{n}.
\]
\end{theorem}

\begin{proof}
The first quotient band consists of witnesses with \(0\le ij<n\). The zero
product contributes \(2n-1\). For each positive integer \(m<n\), every ordered
positive factorization lies inside the square, so it contributes exactly
\(\tau(m)\) witnesses. Summation gives the exact identity.

For the asymptotic, use the classical elementary Dirichlet hyperbola estimate
\[
D(T)=T\log T+(2\gamma-1)T+O(\sqrt T).
\]
For completeness, this follows from the exact identity
\[
D(T)=2\sum_{i=1}^{\lfloor\sqrt T\rfloor}
\left\lfloor\frac{T}{i}\right\rfloor
-\lfloor\sqrt T\rfloor^2
\]
together with the harmonic estimate
\(H_m=\log m+\gamma+O(1/m)\). Applying the result at \(T=n-1\) in the exact
first-band formula yields
\[
U_n(0)=n\log n+(2\gamma+1)n+O(\sqrt n).
\]
Division by \(n^2\) gives the probability statement.
\end{proof}

\begin{remark}
The asymptotic estimate above is the classical elementary
\(O(\sqrt T)\) form of the divisor summatory estimate.
\end{remark}

\section*{Moment identities}

\begin{theorem}[All positive integer moments of the product coordinate]
For every integer \(m\ge1\),
\[
\sum_{q=0}^{n-1}\sum_{r=0}^{n-1}
(qn+r)^mA(n,q,r)
=
\left(\sum_{i=0}^{n-1}i^m\right)^2.
\]
\end{theorem}

\begin{proof}
Each witness \((i,j)\in W_n^2\) contributes to exactly one cell, and at that
cell \(qn+r=ij\). Therefore
\[
\sum_{q,r}(qn+r)^mA(n,q,r)
=
\sum_{i=0}^{n-1}\sum_{j=0}^{n-1}(ij)^m
=
\left(\sum_{i=0}^{n-1}i^m\right)
\left(\sum_{j=0}^{n-1}j^m\right),
\]
and the two factors are identical.
\end{proof}

\begin{corollary}[First moment]
\[
\sum_{q,r}(qn+r)A(n,q,r)
=
\left(\frac{n(n-1)}{2}\right)^2.
\]
\end{corollary}

\begin{proof}
Take \(m=1\) and use
\(\sum_{i=0}^{n-1}i=n(n-1)/2\).\ComplementEndMark
\end{proof}

% END HISTORICAL COMPLEMENT

% NEW MATERIAL -- separate from the historically dated complement.
\clearpage
\section*{Bibliographical note}
\noindent\textit{17 December 2026.}

The one-dimensional multiplicity coordinate of Proposition~1 and the
two-dice realization are recorded in OEIS A399086~\cite{oeis-A399086},
where trailing zero multiplicities are omitted.

\subsection*{OEIS correspondences for Section 5 (Classical projections)}

For the triangular entries below, write \(T(n,k)\) for the entry in
row \(n\), column \(k\) of the indicated sequence, and \(a(k)\)
for an ordinary one-dimensional sequence.

\begin{itemize}
\item \textbf{Quotient distribution.}
For A393470~\cite{oeis-A393470},
\(T(n,q)=\sum_r A(n,q,r)\)
for \(n\ge2\) and \(0\le q\le n-2\); the omitted final quotient
entry is zero. The original array also has the case \(n=1\).

\item \textbf{Remainder distribution.}
For A095026~\cite{oeis-A095026},
\(T(n,r)=\sum_q A(n,q,r)\) for \(0\le r<n\).
This entry also records the divisor-sum and discrete Fourier
descriptions corresponding to Theorems~1 and~2 of the complement.

\item \textbf{Zero-remainder slice.}
For A393746~\cite{oeis-A393746},
\(T(n,q)=A(n,q,0)\) for \(0\le q<n\);
the final zeros are retained.

\item \textbf{First quotient row.}
For A000005~\cite{oeis-A000005}, \(A(n,0,r)=a(r)=\tau(r)\)
when \(0<r<n\).
At the origin, \(A(n,0,0)=2n-1=a(n-1)\) for
A005408~\cite{oeis-A005408}.
The first-row total in Theorem~12 is
\(\sum_r A(n,0,r)=a(n-1)\) for A106633~\cite{oeis-A106633};
its positive contribution is \(a(n-1)\) for
A006218~\cite{oeis-A006218}, the divisor summatory function.

\item \textbf{Zero-remainder column total.}
For A018804~\cite{oeis-A018804},
\(\sum_q A(n,q,0)=a(n)=\sum_{i=1}^n\gcd(i,n)\),
Pillai's gcd-sum function.

\item \textbf{Support.}
A394016~\cite{oeis-A394016} uses positive factors:
\(S(n,k)=T(n-1,k)\) for \(n\ge2\) and \(1\le k\le(n-1)^2\).
In the zero-based convention \(S(n,0)=1\) and entries beyond
\((n-1)^2\) are zero. Equivalently, for \(k>0\),
\(S(n,k)=1\) if and only if \(a(k)<n\) for
A033677~\cite{oeis-A033677}.

\item \textbf{Number of distinct products.}
For A027424~\cite{oeis-A027424},
\(\#\{(q,r):A(n,q,r)>0\}=1+a(n-1)\) for \(n\ge2\);
the value at \(n=1\) is one. Within the product range
\(0\le k\le(n-1)^2\), the complementary number of absent
products is \(a(n-1)\) for A062851~\cite{oeis-A062851}
when \(n\ge2\).
\end{itemize}

\subsection*{Companion papers and classical divisor counting}

The divisor-window formulation is developed in the second paper of this
series~\cite{edmt2}, and the Boolean support and the distinct-product
interpretation in the third~\cite{edmt3}. The finite-window hyperbola
identities in Theorems~9--11 and the first-band asymptotic in
Theorem~12 connect the present coordinates with classical divisor
counting. For the distribution of integers with a divisor in a prescribed
interval and its application to the distinct-product problem, see
Ford~\cite{ford2008}. The first-band asymptotic uses the classical
elementary divisor summatory estimate, as stated in the complement.

\end{document}